\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Local Boolean rules and finite sets}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Finite Sets from Local Boolean Rules and Exact Tests for Missing Rows},
  pdfkeywords={Boolean functions, adjunction, finite sets, directed graphs, closure systems}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\newcommand{\PP}{\mathcal P}
\newcommand{\V}{\mathcal V}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\aff}{\operatorname{aff}_2}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\zz}{\mathbf 0}
\newcommand{\oo}{\mathbf 1}
\newcommand{\dual}{g^{\partial}}
\newcommand{\xor}{\mathbin{\triangle}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Ints}{\mathcal I}
\newcommand{\Gen}{\mathcal G}
\begin{document}
\title{Finite Sets from Local Boolean Rules\\and Exact Tests for Missing Rows}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A row of a directed graph is the set of successors of a vertex.
Apply a Boolean function $g$ to a tuple of rows at every point except
one freely chosen point, where a second function $h$ applies.
We characterize the pairs for which closure under this rule forces
every finite set to be a row. In the binary case with a point adjoined
to the second input, precisely difference, symmetric difference and
NAND qualify. We then fix finitely many rows $B_i$ and ask which
indices can have $B_i\cup U$ represented while $U$ itself is missing.
Varying the graph with these rows fixed, we give a finite closure
test for a prescribed target. When the target may also vary, we give
explicit generators for the family of exact success patterns under
nonempty intersections. They depend only on the infinite cells cut
out by the $B_i$. For nonaffine zero-preserving operations, we
determine the minimum sample size distinguishing successive separation
levels. With variable target every feasible pattern has an extensional
realization in which the missing set is the orbit of finite ordinals.
\end{abstract}



\section{Two questions about representation}

Let $R$ be a directed relation on a nonempty set $X$, with loops
allowed. Write
\[
 N(x)=\{t\in X:xRt\},\qquad \V=\{N(x):x\in X\}.
\]
Call members of $\V$ \emph{rows}. The graph is \emph{extensional}
if $N$ is injective. Interpret $xRt$ as $t$ belonging to $x$.
The domain has no specified empty set, pairing operation or order.

Which single local rules ensure that for every finite list of
vertices there is a vertex whose successors are exactly those on the
list? Consider, for instance, requiring the row
\[
                   (N(y)\cup\{u\})\setminus N(x)
\]
for every $x,y,u$. This prescription makes sense even if
$N(y)\cup\{u\}$ has no representative. Theorem~\ref{thm:force}
answers the question for any fixed finite number of inputs and
any two truth tables, one applied at $u$ and one elsewhere.
The same test characterizes when the rule forces the empty row
and adjunction to \emph{arbitrary} rows.

A second question arises for an infinite set $U\subseteq X$.
Suppose we know that $B_1,\ldots,B_m$ are rows and can test
whether $B_i\cup U$ is a row for each $i$. A successful test
can conceal the part of $U$ inside $B_i$. How much do the combined
answers tell us? For example, if three infinite rows partition $X$,
the symmetric difference rule permits all three tests to succeed
with $U$ missing. For difference or NAND even two successes then
force $U$ to be a row. We prove exact criteria for every finite
sample, including failures, and derive sharp bounds for weighted
samples.

\paragraph{Relation to earlier work.}
The finite-set scheme in the membership interpretation is Vaught's
set theory $\mathsf{VS}$. The empty set and unrestricted single-element
adjunction are the axioms of adjunctive set theory $\mathsf{AS}$
\cite[Sections 2.2.1--2.2.2]{VisserE}. See also
\cite[Section 4.1]{VisserG} for adjunction in the study of sequentiality.
In general, a scheme for externally finite lists does not supply
adjunction to an infinite row. In the extensional NAND case the
resulting set operations are precisely those of the fragment
$\mathsf{NF}_2$ by Gri\v{s}in's axiomatization as reported in \cite[p.~3]{McK}.
See also \cite{Forster} on term models with a universal set. We distinguish these
familiar target theories from the question of which local prescriptions
imply their axioms.

For fixed $u$, the rule uses a pair of operations of the same arity,
as in multi-sorted Boolean operations \cite[Section 2]{DZ}.
Mary and Strozecki study finite vector closures, including individual
coordinate updates \cite[Sections 3 and 5]{MS}. Here one prescription
must work at \emph{every} $u$, with no initial generators beyond a
nonempty row family. Even the existence of the empty row is at issue.

Section~\ref{sec:ordinary} translates classes from Post's lattice
\cite{Post,Bohler} into operations on sets. The finite closure lemma
in Section~\ref{sec:trace} specializes known descriptions of Boolean
relations \cite{CKZ}. We use it to construct graphs realizing
simultaneous presences and absences. In Section~\ref{sec:patterns}
we identify the generators for the exact lists of successes and
show how many tests distinguish adjacent classes.

The author's earlier history graphs use bounded labels
\cite[proof of Lemma 2.2]{LiO} and realize finite rows under full
implementation \cite[Lemma 2.1]{LiH}.
Here neither a history space nor access to a prescribed collection of
tests is assumed. The labels used below take values in the usual
hierarchy of hereditarily finite sets, for which see also \cite{Kirby}.

We work in ZFC except where explicitly indicated. Write $\Fin(X)$
for all finite subsets, including $\varnothing$. On infinite $X$,
any $\V\subseteq\PP(X)$ of cardinality $|X|$ can serve as the rows
of an extensional graph by choosing a bijection $N:X\to\V$.

\section{Classification of local rules}\label{sec:force}

Fix $k\ge1$ and Boolean functions $g,h:\{0,1\}^k\to\{0,1\}$.
For rows $\vec A=(A_1,\ldots,A_k)$ put
$v(t)=(1_{A_i}(t))_{i=1}^k$. The \emph{local rule} requires
\begin{equation}\label{eq:local}
 L_u(\vec A)=\{t\in X\setminus\{u\}:g(v(t))=1\}\ \cup\
             \{t\in\{u\}:h(v(t))=1\}\ \in\V
\end{equation}
for all $\vec A\in\V^k$ and all $u\in X$. Inputs may repeat.
The point $u$ is independent of the owners of the input rows and
may equal any of them. For fixed truth tables this is one first-order
sentence in $R$ and equality. Write $g(\vec A)$ for the ordinary
pointwise operation, $\bar v$ for bitwise complementation and
$\dual(v)=1-g(\bar v)$. A pair is \emph{forcing} if every graph
satisfying \eqref{eq:local} represents all finite sets.

\begin{theorem}[Two truth tables]\label{thm:force}
The pair $(g,h)$ is forcing if and only if
\begin{equation}\label{eq:tests}
 h(\zz)=1,\quad h(\oo)=0,\quad g(\oo)=0,\quad
 g\not\equiv0,\quad g\ne\dual,\quad h\notin\{g,\dual\}.
\end{equation}
For any such pair, \eqref{eq:local} is equivalent to the conjunction
\begin{equation}\label{eq:normal}
 \varnothing\in\V,\qquad
 A\xor F\in\V\ (A\in\V,\ F\in\Fin(X)),\qquad
 g(\vec A)\in\V\ (\vec A\in\V^k).
\end{equation}
It suffices to test forcing on extensional graphs.
\end{theorem}

\begin{proof}
We first give obstructions. Each line of Table~\ref{tab:ob}
gives an extensional model omitting a finite row. Use a countably
infinite domain in the three infinite examples. In the fifth line
$P$ and $Q$ form a partition into infinite sets.
\begin{table}[H]
\centering\small
\caption{Models when a test fails.}\vspace{3pt}\label{tab:ob}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & $|X|$ & Row family\\
\midrule
$h(\zz)=0$ & $1$ & $\{\varnothing\}$\\
$h(\oo)=1$ & $1$ & $\{X\}$\\
$g(\oo)=1$ & $\aleph_0$ & All cofinite sets\\
$g\equiv0$ & $\aleph_0$ & All sets of size at most one\\
$g=\dual$ & $\aleph_0$ & All finite modifications of $P$ or $Q$\\
$h=g$ & $2$ & $\{\varnothing,X\}$\\
$h=\dual$ & $2$ & Both singletons\\
\bottomrule
\end{tabular}
\end{table}
In the self-dual case the input vectors are complementary on the
two blocks outside a finite set, so the output is again a finite
modification of one block. In the last line the vectors at the two
points are complementary and the outputs are opposite. The other
lines follow directly from \eqref{eq:local}.

Assume \eqref{eq:tests} and the local rule.
\emph{Case $g(\zz)=0$.} If there is a nonempty row $A$, use it
in all positions and choose $u\in A$. The output is empty.
Otherwise the empty row is already present. Now let $A$ be any row. Fix a vector $v$ with
$g(v)=1$. Feed $A$ at the ones of $v$ and $\varnothing$ elsewhere.
This copies $A$ off $u$ and adjoins $u$ when $u\notin A$.
To remove $u$ from $A$, adjoin it to each of these inputs first.
The output agrees with $A$ elsewhere and $h(\oo)=0$ removes $u$.

\emph{Case $g(\zz)=1$.} Repeating a row in every position gives
its complement, including at $u$. Choose $v$ with
$g(v)=g(\bar v)$, possible by failure of self-duality. Feeding a
row and its complement according to $v$ gives a constant off $u$.
If neither constant row is available, both $\{u\}$ and
$X\setminus\{u\}$ must therefore be available for each $u$.
Choose $w$ with $h(w)=g(\bar w)$, using $h\ne\dual$.
The two available rows let us prescribe $w$ at $u$ and $\bar w$
elsewhere, giving a constant after all. Thus both constants occur.

Choose $z$ with $b=g(z)\ne h(z)$. For a row $A$ and $u\notin A$,
prescribe $z$ outside $A$ and $(b,\ldots,b)$ on $A$, using
constants, $A$ and its complement. The result takes value $b$
outside $A\cup\{u\}$ and $1-b$ on that union. Complementing if
needed gives adjunction. Applying adjunction to complements gives
deletion.

In both cases we can now make any finite modification. Correcting
the bit at $u$ in \eqref{eq:local} gives the ordinary operation $g$.
Conversely, \eqref{eq:normal} supplies the required output by at
most one change. Starting from the empty row gives every finite set.
\end{proof}

\paragraph{A finite check of the construction.}
Fix a row $A$ and a point $u$. Record a term in $A$ built using
only $L_u$ by three bits, its values at $u$, at an ordinary point
outside $A$ and at an ordinary point in $A$. These are formal input
types, even if some are absent. Start with $(a,0,1)$ for
$a=1_A(u)$ and close under $(h,g,g)$ coordinatewise.
For a forcing pair both starting cases yield
$(0,0,0),(0,0,1),(1,0,1)$. Indeed the proof above works with
$u$ fixed. In the first case $g(\zz)=0$, the first diagonal output
is either empty or $\{u\}$, and a second diagonal step on $\{u\}$
gives the empty row. In the other case the construction of constants
and complements already uses just $A$ and this $u$. Conversely these
three outputs give the empty row, deletion and adjunction, hence
forcing. This gives a second test using at most eight words for
each starting bit. The terms may depend on that bit.

\paragraph{Models and counts.}
Every forcing pair has an extensional model on any infinite $X$,
using all finite and cofinite sets. No finite nonempty graph has
all finite rows, since $2^{|X|}>|X|$. For $k=1,2,3$ there are,
respectively, $0,16,7504$ forcing pairs. One may count them directly.
If $g(\zz)=0$, there are $2^{2^k-2}-1$ choices of $g$ and
$2^{2^k-2}$ choices of $h$ for each. If $g(\zz)=1$, exclude the
$2^{2^{k-1}-1}$ self-dual tables among $2^{2^k-2}$ choices,
then exclude $g$ and $\dual$ from the choices of $h$ for each
remaining $g$.

\subsection{Adjoining a point to one input}

Let $k\ge2$ and consider the requirement
\begin{equation}\label{eq:proposal}
       f(A_1,\ldots,A_{k-1},A_k\cup\{u\})\in\V.
\end{equation}
Here $g=f$ and $h(v)=f(v_1,\ldots,v_{k-1},1)$.

\begin{corollary}\label{cor:binary}
Rule \eqref{eq:proposal} forces all finite rows exactly when it
excludes both one-vertex graphs, $f$ depends essentially on the
last argument and $f$ is not self-dual. For $k=2$ the list is
\[
  D(A,B)=B\setminus A,\qquad
  A\xor B,\qquad
  \operatorname{NAND}(A,B)=X\setminus(A\cap B).
\]
\end{corollary}
\begin{proof}
The singleton exclusions say $h(\zz)=1$ and $h(\oo)=0$.
These imply $g\not\equiv0$ and $g(\oo)=0$. Essential dependence
says $h\ne g$ and also gives $h\ne\dual$ since $h$ ignores the
last bit. Apply Theorem~\ref{thm:force}. In two variables the
exclusions fix $f(0,1)=1$ and $f(1,1)=0$. Of the four completions
the only one absent from the list is $\neg A$, which ignores $B$.
\end{proof}

On infinite $X$, for $D$ and $\xor$ one can use just $\Fin(X)$ as the row family.
For NAND, repeating an input gives complementation and composing
with complementation gives intersection, hence all Boolean operations.
Thus extensional models in this case have exactly the set operations
of $\mathsf{NF}_2$ (empty set, singletons, unions and complements).
In the converse direction these operations include finite changes,
so \eqref{eq:normal} applies.

\begin{theorem}[Tying the point to a row owner]
\label{thm:tie}
Let $A=N(x)$ and $B=N(y)$. For each of the three binary functions in Corollary~\ref{cor:binary}, either restriction $u=y$ or $u=x$
still excludes both singleton graphs but need not give all finite
rows. With $u=y$ two points suffice. With $u=x$ there are countably
infinite extensional examples.
\end{theorem}
\begin{proof}
On a singleton $u=x=y$ automatically, so the exclusions persist. For $u=y$ take two points each leading only to the other. Then $B\cup\{y\}=X$, so all three operations complement the first row. For $u=x$
work on a countably infinite set. For the first two operations arrange
that the rows are precisely the nonempty finite sets, each occurring
once, and $x\notin N(x)$ for every $x$. Match successive unmatched
points and rows alternately, always avoiding membership. Each point
has infinitely many eligible rows and each row has infinitely many
eligible points. Every output contains $x$ and is finite. For the
last operation partition the domain into two infinite sets $D,E$.
Use as rows all $C$ and $D\cup C$ for $C$ finite or cofinite
in $E$. Assign the former bijectively to $D$ and the latter
bijectively to $E$. These rows are closed under complements and
intersections. When $x\in D$ the proposed extra point $x$ is erased
by intersection with $N(x)$. When $x\in E$ its singleton is already
an available row. Thus all required outputs occur, although no
singleton from $D$ does.
\end{proof}

\section{The ordinary operation on rows}\label{sec:ordinary}

Fix a forcing pair. We describe what $g$ adds to the empty row
and finite modifications. The description will also apply to
finite systems of generators where singleton sets are unavailable.
Identify sets with their indicator functions. A Boolean function is
\emph{affine} if its multilinear polynomial over $\F$ has degree at
most one. In the nonaffine case with $g(\zz)=0$ put
\begin{equation}\label{eq:r}
 r=r(g)=\min\{\,|W|:\varnothing\ne W\subseteq g^{-1}(1),\
                     \textstyle\bigwedge_{v\in W}v=\zz\,\},
\end{equation}
with minimum $\infty$ if no such $W$ exists. The meet is coordinatewise.
This records the first failure of $1$-separation by degree
\cite{Bohler}. In particular $r\ge2$.

A family of sets is \emph{bounded in} $\mathcal A$ if some member of
$\mathcal A$ contains their union. For $2\le r\le\infty$ consider
the following property of $\mathcal A$.
\begin{description}[leftmargin=3.1em,labelwidth=2.6em]
\item[$(U_r)$] A finite nonempty family of members has union in
$\mathcal A$ whenever every nonempty subfamily of size less than $r$
is bounded in $\mathcal A$.
\end{description}
For $r=2$ this gives all finite nonempty unions. For $r=\infty$
it requires just bounded unions.

\begin{theorem}[Closure under the ordinary operation]\label{thm:ordinary}
Let $\varnothing\in\mathcal A\subseteq\PP(Z)$ on any set $Z$.
Closure under $g$ is equivalent to the corresponding condition below.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $g$ is affine, $\mathcal A$ is a vector subspace of $\F^Z$.
\item If $g(\zz)=1$, $\mathcal A$ is a Boolean algebra of subsets of $Z$
containing $Z$.
\item Otherwise $\mathcal A$ is closed under set difference and
satisfies $(U_{r(g)})$.
\end{enumerate}
\end{theorem}
\begin{proof}
An affine $g$ with values $1,0$ at $\zz,\oo$ would have an odd number
of nonzero linear coefficients and be self-dual. Thus an admissible
affine $g$ is the sum of a positive even number of variables. Putting
zero in all but two of these positions gives symmetric difference,
proving (i).

For (ii), diagonal substitution gives complementation, so both
constants occur. The function is nonaffine. Choose a monomial of
smallest degree $d\ge2$ among its nonlinear terms in the unique
multilinear polynomial. Set the variables outside its support to
zero. Only this product and affine terms remain. Set $d-2$ of the
remaining variables to one. The binary result has an $xy$ term
and so has odd weight in its truth table. By complementing inputs
and, if necessary, the output, we obtain intersection. This proves
(ii), since Boolean algebras are closed under every Boolean operation.

For (iii), take $v$ with $g(v)=1$. Substituting $x$ on its ones
and $y$ on its zeros gives $x\setminus y$ in set notation if
$g(\bar v)=0$, and gives symmetric difference otherwise.
In the latter case isolate a minimal nonlinear product as above,
setting outside variables to zero. Cancel the remaining linear terms
by symmetric difference. Identifying variables in two nonempty
groups yields intersection, hence difference via
$A\setminus B=A\xor(A\cap B)$.

Difference alone gives intersections and bounded finite unions,
by taking relative complements within a common upper bound.
Suppose $r<\infty$ and $A_1,\ldots,A_m$ satisfy the hypothesis
of $(U_r)$. Induct on $m$. For $m<r$ there is a common bound.
Otherwise partition the indices into $r$ nonempty groups.
Each group union $Q_\ell$ and each union of a proper selection
of groups belongs to $\mathcal A$ by induction, allowing the empty
union. Put
\[
 P_\ell=Q_\ell\setminus\bigcup_{a<\ell}Q_a\qquad(1\le\ell\le r).
\]
Every proper selection of these disjoint parts has a union bounded
by the corresponding union of groups, hence available. Take $r$
vectors $v^1,\ldots,v^r$ witnessing \eqref{eq:r}. For input $j$
use the union of the $P_\ell$ with $v^\ell_j=1$. Each selection
is proper. Applying $g$ gives exactly the full union, since
$g(\zz)=0$ off the parts.

Conversely, split the domain according to its input vectors. Every
cell corresponding to $v\in g^{-1}(1)$ has at least one positive
coordinate, so intersections and differences give that cell.
Any nonempty collection of fewer than $r$ such cells is contained
in one input by \eqref{eq:r}. Property $(U_r)$ therefore supplies
their total union, the required output.
\end{proof}

\begin{example}[Strict levels]\label{ex:level}
For each finite $r\ge2$, partition a countably infinite set into $r$
infinite blocks. Take all finite modifications of proper unions of
blocks. This family is difference closed and fails $(U_r)$ on the
individual blocks. It satisfies $(U_{r+1})$ since any unbounded
finite family covers all blocks modulo finite sets, and at most
$r$ of its members suffice to do so. For $r\ge3$ the function on
$r$ bits true exactly at weight $r-1$ has parameter $r$. For $r=2$
take the ternary function true only at $100,010$. Difference has
parameter $\infty$. Each of these $g$ works with $h(v)=1-v_1$
by \eqref{eq:tests}.
\end{example}

\section{A finite test for a prescribed target}\label{sec:trace}

Fix an infinite set $X$, a forcing pair and a list of subsets
$B_1,\ldots,B_m$ of $X$, $m\ge1$. These sets, called \emph{masks},
must all be rows. They may repeat. For $U\subseteq X$ the test at
$i$ succeeds if $B_i\cup U$ is a row. A set $J\subseteq[m]=\{1,\dots,m\}$ is
\emph{feasible for $U$} if some graph satisfying the rule has all
the specified masks as rows and
\begin{equation}\label{eq:feasible}
 U\notin\V,\qquad \{i:B_i\cup U\in\V\}=J.
\end{equation}
Thus the graph may vary. We call $J$ \emph{feasible} if it is feasible
for at least one $U$. We study a fixed graph separately in
Section~\ref{sec:fixed}.

For $s\in\{0,1\}^m$, let $X_s$ be the set of points whose membership
vector in the masks is $s$. Put
\[
 S=\{s:X_s\text{ is infinite}\},\qquad
 T=\{(s,a):\{t\in X_s:1_U(t)=a\}\text{ is infinite}\}.
\]
Both are finite nonempty sets. On $T$ define the functions
\begin{equation}\label{eq:gen}
 b_i(s,a)=s_i,\qquad e(s,a)=a,\qquad y_i(s,a)=s_i\lor a,\qquad
 \Gen_J=\{b_i:1\le i\le m\}\cup\{y_j:j\in J\}.
\end{equation}
We identify a function with its support when using set operations.
Let $\cl_g(\Gen_J)$ be the least family on $T$ containing $0$ and
$\Gen_J$ and closed under pointwise $g$. Equivalently it consists of
values of terms made from these generators, zero and $g$.

\begin{theorem}[Prescribed target]\label{thm:trace}
For the given $U$, feasibility is equivalent to
\begin{equation}\label{eq:trace}
 e\notin\cl_g(\Gen_J)
 \quad\text{and}\quad
 y_i\notin\cl_g(\Gen_J)\quad\text{for all }i\notin J.
\end{equation}
Whenever these conditions hold, there is an extensional witness.
\end{theorem}
\begin{proof}
The cells indexed by $T$ cover all but finitely many points of $X$.
Every term evaluated on the actual generating sets is a row by
\eqref{eq:normal}. If its values agree with $e$ or a forbidden $y_i$
on $T$, a finite modification gives that very set, contradicting
\eqref{eq:feasible}.

Conversely take the unions of cells specified by the members of
$\cl_g(\Gen_J)$ and all finite modifications of those unions.
This family contains the masks and all requested successes. It
contains the empty set and is closed under $g$, since only finitely
many exceptions arise from finitely many inputs and the omitted
finite cells. Distinct codes disagree on an infinite cell, so no
forbidden set occurs. The family has cardinality $|X|$, as it
contains $\Fin(X)$ and is a finite union of families of that size.
An extensional assignment of rows now works by Theorem~\ref{thm:force}.
\end{proof}

\paragraph{Finite closure and prior work.}
There is a standard interpretation of the next lemma in terms of
the relations defining Boolean co-clones. The coordinates are the
elements of $T$ and each generator is a Boolean tuple. Equalities
true of all generators identify equal signatures. For a nonempty
$D\subseteq T$, the negative clause
$\bigvee_{t\in D}\neg x_t$ holds on every generator precisely when
no generator covers $D$. Requiring $q$ to satisfy all such clauses
of width less than $r$ is exactly \eqref{eq:cover} below.
These are the plain bases of Creignou, Kolaitis and Zanuttini
\cite[Corollary 1(4) and Table 2]{CKZ} for the relevant relations,
including negative units at $r=2$ and unbounded finite widths at
$r=\infty$. The linear and Boolean cases use homogeneous equations
and equalities, respectively. We include a direct proof to specify
the generators that are available here.

\begin{lemma}[Evaluating the finite closure]\label{lem:signature}
Two points of $T$ have the same \emph{signature} if they agree on
every function in $\Gen_J$. For affine $g$, the closure is the
$\F$-span of $\Gen_J$. For $g(\zz)=1$, it consists of all functions
constant on each signature class. In the remaining case a function
$q$ belongs to the closure precisely when it is constant on each class
and satisfies
\begin{equation}\label{eq:cover}
 \forall\,\varnothing\ne D\subseteq q^{-1}(1),\quad
 |D|<r(g)\ \Longrightarrow\
 \exists\,p\in\Gen_J\ \ \forall t\in D\quad p(t)=1 .
\end{equation}
\end{lemma}
\begin{proof}
The first two conclusions follow from Theorem~\ref{thm:ordinary}
and the description of a finite Boolean algebra by its atoms.
All terms respect signatures. In the third case prove
\eqref{eq:cover} by induction on terms. The condition holds for
zero and the generators. At fewer than $r$ points where the output
of $g$ is one, some single argument is one throughout, by
\eqref{eq:r}. Apply induction to that argument.

For sufficiency, each positive class has a generator equal to one
there, by the singleton instance of \eqref{eq:cover}. Cut this
generator down to the class by intersections and differences with
the others. For fewer than $r$ positive classes choose one point
from each. A generator covering those points covers the classes
themselves. Property $(U_r)$ now gives the union of all positive
classes. The empty union is available from the start.
\end{proof}

\begin{corollary}[Splitting all infinite cells]\label{cor:double}
Feasibility with variable $U$ is equivalent to \eqref{eq:trace}
on $T_*=S\times\{0,1\}$. One countably infinite $U$ can be used
for every feasible $J$ and every forcing pair, with the graph
allowed to change.
\end{corollary}
\begin{proof}
Every $T$ above is a subset of $T_*$. A term giving a forbidden
function on $T_*$ would give the same function after restriction
to $T$. Thus absence on $T$ implies absence on $T_*$.
Conversely, choose a countably infinite subset of each infinite
$X_s$ leaving an infinite remainder. Their union realizes $T_*$.
Apply Theorem~\ref{thm:trace}.
\end{proof}

\section{Exact success patterns and optimal bounds}\label{sec:patterns}

Identify bit vectors with their supports in $[m]$. For any nonempty
$P\subseteq\{0,1\}^m$, write
\[
 \Ints(P)=\left\{\bigcap_{p\in Q}p:\varnothing\ne Q\subseteq P\right\},
 \qquad
 \aff(P)=\left\{\sum_{p\in Q}p:Q\subseteq P,\ |Q|\text{ odd}\right\},
\]
where sums are over $\F$. An intersection may be empty, but the
indexing family must be nonempty. These are the model sets of the
Horn and affine envelopes, respectively \cite[Theorem 3]{KKS}
and \cite[Lemma 2.6]{HSSW}. See also the closure characterizations
in \cite[Theorem 3.9]{Patey}. Our question is which families give
the exact success lists under these operations. Write $S_J=\{s\in S:J\subseteq s\}$
and, when $S_J\ne\varnothing$, $C_J=\bigcap_{s\in S_J}s$.

\begin{theorem}[Exact patterns]\label{thm:patterns}
With the masks fixed and the target allowed to vary, the following
are necessary and sufficient for feasibility of $J$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For affine $g$, $J\in\Ints(\aff(S))$.
\item For $g(\zz)=1$, $J\in\Ints(S)$.
\item For nonaffine $g$ with $g(\zz)=0$, one has $S_J\ne\varnothing$ and
\begin{equation}\label{eq:nonlinear}
 J=\{i\in C_J:y_i\text{ satisfies \eqref{eq:cover} on }T_*
                           \text{ with the generators }\Gen_J\}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Work on $T_*$ by Corollary~\ref{cor:double}.

\emph{Affine case.} Put $d_i(s)=1+s_i$ and
$W=\Span_{\F}\{d_j:j\in J\}\subseteq\F^S$. Since
$y_i=b_i+e d_i$, the span of the generators is the direct sum
of the span of the $b_i$ and $eW$. Indeed, restriction to $a=0$
detects the first summand. Hence the test is
\begin{equation}\label{eq:afftest}
  1\notin W,\qquad d_i\notin W\quad(i\notin J).
\end{equation}
A functional $\lambda$ on $\F^S$ with $\lambda(1)=1$ is summation
over an odd subset of $S$. Let $p$ be the sum of that subset.
Then $\lambda(d_i)=1+p_i$, so $\lambda$ kills $W$ precisely when
$J\subseteq p$. By \eqref{eq:afftest} there is such a functional
killing $W$. For each $i\notin J$ it can additionally be chosen
with $\lambda(d_i)=1$, since the two nonzero classes of $1$ and
$d_i$ in the quotient are equal or linearly independent. The
resulting supports intersect in $J$, including the case $J=[m]$
where a single functional suffices. Conversely, any nonempty family
of odd sums with intersection $J$ supplies functionals certifying
all the exclusions in \eqref{eq:afftest}.

\emph{Nonaffine cases.} The $b_i$ distinguish different $s$.
The two points $(s,0),(s,1)$ agree on every $y_j$ for $j\in J$
exactly when $s\in S_J$. If $S_J$ is empty, all signatures are
distinct and $e$ belongs to the closure. Indeed $J$ is then nonempty,
and any $y_j$ with $j\in J$ covers all positive points of $e$ if
\eqref{eq:cover} is needed. If $S_J$ is nonempty, $e$ fails to
respect signatures. The function $y_i$ respects them precisely when
$i\in C_J$. Lemma~\ref{lem:signature} therefore gives (iii), and
in (ii) gives $J=C_J$ with $S_J$ nonempty, equivalently
$J\in\Ints(S)$.
\end{proof}

\begin{corollary}[Difference]\label{cor:diff}
Write $B\subseteq^* C$ if $B\setminus C$ is finite.
For $D$, feasibility means $S_J\ne\varnothing$ and
\[
 J=\{i\in C_J:\text{some } B_k\text{ is cofinite, or }
                            B_i\subseteq^* B_j\text{ for some }j\in J\}.
\]
\end{corollary}
\begin{proof}
Here $r=\infty$. On the finite set $T_*$ the entire support of
$y_i$ must be covered by one generator. All $(s,1)$ belong to
this support, so a covering $b_k$ must be one on every infinite
cell. A generator $y_j$ covers precisely when $s_i\le s_j$
on $S$, as seen by setting $a=0$.
\end{proof}

\begin{example}[Three masks]\label{ex:three}
If three infinite masks partition $X$, then $S=\{100,010,001\}$.
Their odd sum is $111$, so all three tests can succeed for symmetric
difference while $U$ is missing. Concretely, split each block into two infinite
parts and take $U$ to be the union of the first parts. In the span
of the masks and all three proposed outputs, the change of value
between the two parts of each block gives a three-bit vector of
even weight. It is zero for a mask and has weight two for an output.
For $U$ it has weight three. Finite modifications preserve these
values modulo finite exceptions. For any nonaffine rule two
successes would already make $S_J$ empty.

If instead
$S=\{111,100,010,001\}$, then $J=\{1,2\}$ gives $C_J=[3]$.
Difference permits exactly these two successes since $B_3$ has
no indicated upper bound. NAND forces the third success whenever
the first two succeed and $U$ is missing.
\end{example}

\begin{theorem}[Weighted maximum]\label{thm:weight}
For $w_i\ge0$ the largest total weight of successes compatible with
a missing target, over all graphs and targets for these masks, is
\begin{equation}\label{eq:max}
 \max_{J\ {\rm feasible}}\ \sum_{i\in J}w_i
 =\begin{cases}
 \displaystyle\max_{p\in\aff(S)}\sum_{i\in p}w_i &\text{if $g$ is affine},\\[4pt]
 \displaystyle\max_{p\in S}\sum_{i\in p}w_i &\text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:patterns}, every feasible $J$ is contained
in a support on the relevant right-hand side. Each such support
is itself feasible. In (i) and (ii) take a one-member intersection.
In (iii) put $J=p\in S$, so $C_J=J$ and each required $y_j$
is itself a generator.
\end{proof}

\begin{corollary}[A common half bound]\label{cor:half}
Suppose the masks list once each member of a finite subgroup
$L\le(\PP(X),\xor)$ of order $2^d$, $d\ge1$. Under any forcing rule
a missing $U$ permits at most $2^{d-1}$ successes. If all masks are
finite the maximum is zero, and otherwise the half bound is attained
in some model. Omitting the empty mask gives the sharp general
fraction $2^{d-1}/(2^d-1)$.
\end{corollary}
\begin{proof}
Evaluation at a point is a linear functional on $L$. All vectors
in $S$, and their odd sums, are therefore linear functionals listed
by their values on $L$. A nonzero one has weight $2^{d-1}$.
There is one in $S$ exactly when some mask is infinite. Apply
\eqref{eq:max}, noting that the empty mask always fails when $U$
is missing. For the punctured list one may always restore the empty
mask, which is a row in every model.
\end{proof}

The local rule need not supply closure of the whole row family
under symmetric difference. The subgroup assumption is on the
chosen sample alone. A translate can behave differently, as the
example in the next section shows.

\subsection{Which separation levels can a sample distinguish?}

The optimal total weight in \eqref{eq:max} is the same for all
nonaffine rules. The exact set of successes detects differences that
the optimum cannot. To see this we eliminate the doubled trace in
Theorem~\ref{thm:patterns}(iii).

Assume that $g$ is nonaffine with $g(\zz)=0$. For $r=r(g)$ put
\[
 \mathcal K_r=\left\{K\subseteq S:0<|K|<r,\
                       \bigcap_{s\in K}s=\varnothing\right\},
 \qquad
 D_i(K)=\{j\in[m]:s_i\le s_j\text{ for all }s\in K\}.
\]
Thus $j\in D_i(K)$ means that on these cells the $i$th mask is
contained in the $j$th. We continue to allow the target to vary.

\begin{theorem}[Intersection generators and sharp sample size]\label{thm:levels}
The family of feasible success sets is
\begin{equation}\label{eq:generators}
 \Ints\left(S\ \cup\
 \{p\setminus D_i(K):p\in S,\ i\in[m],\ K\in\mathcal K_r\}\right).
\end{equation}
At $r=2$ it equals $\Ints(S)$. All $r>m$, including $\infty$,
give the same family as difference. For each integer $d\ge2$,
the smallest number of masks for which levels $d$ and $d+1$ can
give different families is exactly $d$.
\end{theorem}
\begin{proof}
For any $J$, the covering condition \eqref{eq:cover} for $y_i$
fails exactly when
\begin{equation}\label{eq:fail}
          J\cap D_i(K)=\varnothing
          \quad\text{for some }K\in\mathcal K_r .
\end{equation}
Indeed, project a nonempty uncovered set of fewer than $r$ positive
points onto $S$ to obtain $K$. No $b_k$ covers it, so the intersection
of $K$ is empty. For each $j\in J$, some $y_i$-positive point has
$y_j=0$. It has the form $(s,0)$ with $s_i=1$ and $s_j=0$.
Conversely, given such $K$, take the points $(s,1-s_i)$ for $s\in K$.
All have $y_i=1$ and no generator covers them.

If $J$ is feasible, start with the nonempty family $S_J$ whose
intersection is $C_J$. For each $i\in C_J\setminus J$ choose $K$
from \eqref{eq:fail} and include $p\setminus D_i(K)$ as another
factor, with $p\in S_J$. It contains $J$ and omits $i$, since
$i\in D_i(K)$. This realizes $J$ in \eqref{eq:generators}.

Conversely, suppose $J$ is an intersection of one or more factors in
\eqref{eq:generators}. Each factor is contained in some $p\in S_J$, so
$S_J\ne\varnothing$. An $i\in C_J\setminus J$ must be excluded by
a factor $p\setminus D_\ell(K)$ with $i\in D_\ell(K)$. Transitivity of
the coordinate inequalities gives $D_i(K)\subseteq D_\ell(K)$.
Since $J$ misses $D_\ell(K)$, \eqref{eq:fail} holds for $i$. Each $j\in J$ passes the covering test
by its own generator. This proves feasibility by \eqref{eq:nonlinear}.

For $r=2$ the only possible $K$ is $\{\varnothing\}$ and the only
new candidate factor is then $\varnothing$, already in $S$. For
$r>m$, any uncovered set can be reduced to at most $m$ points.
Keep one point missed by each $y_j$ with $j\in J$ and one missed
by each $b_j$ with $j\notin J$. Since $b_j\le y_j$, the retained
points still have no common covering generator. Thus all levels
above $m$ give the test for $r=\infty$, so fewer than $d$ masks cannot
separate $d$ from $d+1$.

For equality take $m=d$, $J=[m]\setminus\{m\}$ and
\[
 S=\{[m],\varnothing\}\ \cup\
            \{[m]\setminus\{j\}:j\in J\}.
\]
Realize these patterns on disjoint infinite blocks. Then
$S_J=\{[m]\}$, so the only required failure is at $i=m$.
A witness $K$ in \eqref{eq:fail} must contain $\varnothing$
to omit $m$ from its intersection, and must contain each
$[m]\setminus\{j\}$ to exclude $j$ from $D_m(K)$. Together these
$m$ cells suffice. Thus $J$ is feasible precisely when $r>m$.
Example~\ref{ex:level} supplies rules at all these levels.
\end{proof}

\section{Tests within a fixed graph}\label{sec:fixed}

Now keep $\V$ fixed and write $G=\{B\in\V:B\cup U\in\V\}$.
For the three operations of Corollary~\ref{cor:binary} this test
has a direct interpretation in terms of the original rule.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:batch}
Let $f$ be one of these operations and assume \eqref{eq:proposal}.
For $B\in\V$, one has $B\in G$ if and only if $f(A,B\cup U)\in\V$
for every $A\in\V$. In particular $G=\V$ implies $U\in\V$.
The converse holds for NAND and may fail for the other two.
\end{proposition}
\begin{proof}
For necessity apply ordinary $f$ to the two rows. For sufficiency
use $A=\varnothing$ in the first two cases, and $A=X$ followed
by complementation for NAND. Take $B=\varnothing$ for the implication.
A Boolean algebra is closed under unions.

For the failures let $P,Q,H$ partition a countably infinite domain
into infinite blocks. Put $U=P\cup Q$ and $B=Q\cup H$. For difference
take all finite modifications of unions of blocks contained in
either $U$ or $B$. For symmetric difference use all finite modifications
of members of the binary span of $U,B$. Both families admit extensional
assignments and satisfy \eqref{eq:normal} for their respective operations.
Both contain $U,B$ but omit $U\cup B=X$.
\end{proof}

Requiring success for every $B$ and every external $U$ is impossible.
The set $\{x:x\notin N(x)\}$ cannot be a row. Even a single infinite
coinfinite target can be omitted by the finite and cofinite model,
although each finite part occurs.

For the next theorem it suffices that $\V$ be a subgroup under
symmetric difference. This holds in particular for any forcing
affine rule. A successful output means $Y=B_0\cup U$ for some
$B_0\in G$.

\begin{theorem}[Paired successes]\label{thm:coset}
The family $G$ is empty or a coset of the subgroup
\[
                 H=\{D\in\V:D\cap U\in\V\}.
\]
Fix any successful output $Y$. Each of the following is equivalent
to $U\in\V$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There exist $B,C\in G$ with $B\xor C=Y$, possibly $B=C$.
\item There exists a nonempty finite set of rows invariant under
$B\mapsto B\xor Y$ in which strictly more than half the rows succeed.
\end{enumerate}
Moreover $G=\V$ if and only if every $D\in\V$ is a difference
$B\xor C$ of two successes.
\end{theorem}
\begin{proof}
Intersection with $U$ is linear into $\F^X$, so $H$ is a subgroup.
For $B\in G$ and $D\in\V$ one has
\[
 (B\cup U)\xor\big((B\xor D)\cup U\big)=D\setminus U .
\]
Thus $B\xor D\in G$ exactly when $D\cap U\in\V$, proving the coset
description. In (i) we obtain $Y\in H$, whence $U=Y\cap U\in\V$.
In (ii) the successes meet their translate by $Y$, giving (i).
Conversely, if $U\in\V$, both $\varnothing$ and $Y$ succeed since
$Y\supseteq U$. They give the pair and the invariant set
$\{\varnothing,Y\}$, even if $Y=\varnothing$.
If $G$ is nonempty its set of pairwise differences is $H$, yielding
the last equivalence.
\end{proof}

\begin{example}\label{ex:cofinite}
On a countably infinite domain assign the finite and cofinite rows
bijectively. For any infinite coinfinite $U$, exactly the cofinite
rows succeed. Every nonempty finite sample invariant under
complementation has exactly half its members successful, and $X$
is a successful output. The subgroup generated by $X$ and $d-1$
distinct singletons realizes equality in Corollary~\ref{cor:half}.
Translating any finite subgroup of finite sets by $X$ gives only
successes. Thus even unanimous success on an arbitrary translated
sample need not recover $U$.
\end{example}

\paragraph{Bounds and separation.}
Let $M$ be a transitive set closed under pairing, union and bounded
separation. Take $X=M$ and $\V=M$ as a family of subsets of $X$.
Symmetric differences are available by bounded separation in a
binary union. For $a\in M$ let $U=\{z\in M:z\subseteq a\}$.
One successful output $Y$ already puts $U$ in $M$, by separating
$z\subseteq a$ inside $Y$. Likewise for the range of a total function
on $a$ given over $M$ by a bounded formula with parameters in $M$,
one can separate its range inside $Y$ using a quantifier bounded by
$a$. For other defining formulas the paired test may extract a set
without using that instance of separation. It still requires an
available bound and gives no general boundedness or Replacement
principle.

\Needspace{16\baselineskip}
\section{Finite labels and the ordinal orbit}\label{sec:orbit}

Return to an arbitrary forcing pair. Call $x$ \emph{bounded} if there is a finite bound on the lengths of directed
walks starting at $x$. Define its label recursively by
\[
   \lambda(x)=\{\lambda(t):t\in N(x)\}.
\]
Write $\mathcal H_{\rm fin}=\bigcup_{n<\omega}V_n$, with
$V_0=\varnothing$ and $V_{n+1}=\PP(V_n)$. On the quotient by equality
of bounded labels put $[t]\in_*[x]$ if $\lambda(t)\in\lambda(x)$.
Equivalently some representative of $[t]$ occurs in the row of
a representative of $[x]$. Thus membership reads the arrows in
reverse order.

\begin{corollary}[Labels and iteration]
\label{cor:labels}
In every such model there is a relation of change on the
vertices with a successor at every vertex and no stationary step.
The bounded points modulo equality of their recursively computed
labels carry all of $\mathcal H_{\rm fin}$ with membership.
If rows determine points uniquely, there is a parameter-free
initial point and a parameter-free operation whose orbit from it
realizes the successive finite ordinals.
\end{corollary}
\begin{proof}
Take the change $N(z)=\{x\}\setminus N(x)$ from $x$ to $z$.
The row exists and the bit at $x$ changes. For every finite set of
already realized bounded labels take one representative per label
and use its finite set of representatives as a row. Induction
beginning at the empty row gives every hereditarily finite label.
Conversely bounded labels are hereditarily finite because a point with walk lengths at most $n$
has its label in $V_{n+1}$, by induction. The label of such a point
is a subset of the finite set $V_n$, even if the row has infinitely
many representatives. In the extensional case start at the unique vertex with
empty row and iterate $N(z)=N(x)\cup\{x\}$, available by \eqref{eq:normal}. The successive rows consist exactly of
the preceding points. In particular all points of this orbit are
distinct.
\end{proof}

Boundedness is an external condition. The changing relation supplies
available steps and imposes no dynamics. In an extensional model
each finite iterate is individually definable without parameters.
Write $O$ for the set of iterates, starting at the empty row.
Nothing here requires $O$ itself to be a row. In
Example~\ref{ex:cofinite} one can take $U=O$, since infinitely many
vertices have infinite rows and hence lie outside~$O$.

\begin{theorem}[Realizing the target as the orbit]\label{thm:orbit}
If $J$ is feasible for a specified $U$, there is an extensional
witness with $U=O$ exactly when $U$ is countably infinite and
$X\setminus U$ is infinite. Consequently every feasible pattern
with variable target is realized with $U=O$.
\end{theorem}
\begin{proof}
The orbit is countably infinite and only one of its vertices has
a singleton row. All singletons occur, so infinitely many vertices
lie outside the orbit. Conversely enumerate $U$ without repetitions
as $(u_n)_{n<\omega}$. In the family of Theorem~\ref{thm:trace}
prescribe
\[
                 N(u_n)=\{u_j:j<n\}.
\]
These rows are present and distinct. There remain $|X|$ unused
rows, as witnessed by the unused singletons, and $|X|$ unused
vertices since $X\setminus U$ is infinite and $U$ countable.
Complete the assignment bijectively. The local rule depends only
on the family, so feasibility is preserved. Corollary~\ref{cor:double}
supplies a target of the required size and complement for the last
assertion.
\end{proof}

\subsection{Choosing representatives without extensionality}

The distinction between a successor at every step and an actual
sequence of representatives can be made precise. We work in ZF
for the rest of this section. Dependent choice (DC) says that
from each specified point of a serial relation on a set there
is an infinite sequence following the relation.

\begin{proposition}\label{prop:dc}
Fix any pair satisfying \eqref{eq:tests}. Over ZF, DC is equivalent
to the assertion that every graph satisfying \eqref{eq:local},
without assuming extensionality, admits a sequence $(x_n)_{n<\omega}$
with
\[
 N(x_0)=\varnothing,\qquad N(x_{n+1})=N(x_n)\cup\{x_n\}.
\]
For extensional graphs this assertion is a theorem of ZF.
\end{proposition}
\begin{proof}
The construction of the empty row and adjunction in
Theorem~\ref{thm:force} uses no choice. Apply DC to the resulting
serial relation. In the extensional case ordinary recursion suffices.

Conversely let $E$ be a serial relation on a set $A$ and fix $a\in A$.
Construct a set $X$ of terms $(i,F,t)$ of finite height with
$i\in\{0,1\}$ and state $t\in A$. At height zero take both terms
with $F=\varnothing$ and $t=a$. At height $n+1$ take every nonempty
finite set $F$ of earlier terms whose maximum height is $n$.
If $F$ has a unique term of maximum height with state $s$, allow
all $t$ with $sEt$. Otherwise allow just $t=a$. Include both tags
for every allowed state. Finite induction using singleton $F$ gives
terms at every height, without choosing a sequence. In particular
$X$ is infinite.

Give $(0,F,t)$ row $F$ and $(1,F,t)$ row $X\setminus F$.
For every finite $F\subseteq X$, both $F$ and $X\setminus F$
occur as rows. Indeed, nonempty $F$ has a maximum term height
and at least one state is allowed by seriality. For the empty set
use the terms of height zero. These rows exhaust the family of
finite and cofinite sets, which satisfies the rule.
Any sequence as in the statement has finite rows throughout,
so all its tags are zero. Its rows are precisely the sets of previous
terms. Inductively $x_n$ has height $n$, and $x_n$ is the unique
highest term in the row of $x_{n+1}$. The sequence of states therefore
follows $E$ starting at $a$, as required.
\end{proof}

\Needspace{8\baselineskip}
\section*{AI use declaration}
OpenAI's ChatGPT assisted with developing arguments, checking proofs,
searching the literature and editing the exposition.


\clearpage
\begin{thebibliography}{99}

\bibitem{Bohler} E. B\"ohler, N. Creignou, M. Galota, S. Reith,
H. Schnoor and H. Vollmer,
Complexity classifications for different equivalence and audit problems
for Boolean circuits, \emph{Logical Methods in Computer Science}
\textbf{8} (2012), no.~3, article 27, 1--25.
\href{https://lmcs.episciences.org/1172/pdf}{Full text}.

\bibitem{CKZ} N. Creignou, P. Kolaitis and B. Zanuttini,
Structure identification of Boolean relations and plain bases for co-clones,
\emph{Journal of Computer and System Sciences} \textbf{74} (2008), 1103--1115.
\href{https://doi.org/10.1016/j.jcss.2008.02.005}{doi:10.1016/j.jcss.2008.02.005}.

\bibitem{DZ} V. David and D. N. Zhuk,
On the lattice of multi-sorted relational clones on a two-element set.
\href{https://arxiv.org/abs/2505.06033}{arXiv:2505.06033}.

\bibitem{Forster} T. E. Forster,
Term models for weak set theories with a universal set,
\emph{Journal of Symbolic Logic} \textbf{52} (1987), 374--387.
\href{https://doi.org/10.2307/2274387}{doi:10.2307/2274387}.

\bibitem{HSSW} K. Henshall, P. Schachte, H. S{\o}ndergaard and L. Whiting,
An algorithm for affine approximation of binary decision diagrams,
\emph{Chicago Journal of Theoretical Computer Science} (2010), article 11, 1--26.
\href{https://doi.org/10.4086/cjtcs.2010.011}{doi:10.4086/cjtcs.2010.011}.

\bibitem{KKS} H. Kautz, M. Kearns and B. Selman,
Horn approximations of empirical data, \emph{Artificial Intelligence}
\textbf{74} (1995), 129--145.
\href{https://doi.org/10.1016/0004-3702(94)00072-9}{doi:10.1016/0004-3702(94)00072-9}.

\bibitem{Kirby} L. Kirby, A hierarchy of hereditarily finite sets,
\emph{Archive for Mathematical Logic} \textbf{47} (2008), 143--157.
\href{https://doi.org/10.1007/s00153-008-0073-7}{doi:10.1007/s00153-008-0073-7}.

\bibitem{LiO} Y. Li, First-Order Recovery of Successor Closures on
the Space of Finite Observations, Hexagon (2026).
\href{https://hexagonmath.org/pdf/2612.05836v1}{2612.05836v1}.

\bibitem{LiH} Y. Li, Full Power Sets and Definable Tests over
Graphs of Histories, Hexagon (2026).
\href{https://hexagonmath.org/pdf/2612.05850v1}{2612.05850v1}.

\bibitem{MS} A. Mary and Y. Strozecki, Efficient enumeration of solutions
produced by closure operations, \emph{Discrete Mathematics \& Theoretical
Computer Science} \textbf{21} (2019), no.~3, article 22.
\href{https://doi.org/10.23638/DMTCS-21-3-22}{doi:10.23638/DMTCS-21-3-22}.

\bibitem{McK} Z. McKenzie,
The subset relation and 2-stratified sentences in set theory and
class theory, version 4 (2022).
\href{https://arxiv.org/abs/2012.07272}{arXiv:2012.07272}.

\bibitem{Patey} L. Patey,
The complexity of satisfaction problems in reverse mathematics.
\href{https://arxiv.org/abs/1411.1592}{arXiv:1411.1592}.

\bibitem{Post} E. L. Post,
\emph{The Two-Valued Iterative Systems of Mathematical Logic},
Annals of Mathematics Studies, no.~5, Princeton University Press, 1941.
\href{https://www.jstor.org/stable/j.ctt1bgzb1r}{JSTOR}.

\bibitem{VisserE} A. Visser, Enayat theories.
\href{https://arxiv.org/abs/1909.08877}{arXiv:1909.08877}.

\bibitem{VisserG} A. Visser,
Growing commas: A study of sequentiality and concatenation,
\emph{Notre Dame Journal of Formal Logic} \textbf{50} (2009), 61--85.
\href{https://doi.org/10.1215/00294527-2008-028}{doi:10.1215/00294527-2008-028}.
\end{thebibliography}
\end{document}